\documentclass[11pt]{article}
\usepackage[margin=.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\palomar}{\href{https://palomar-registry.org/entry.html?id=PALOMAR-2027-01-03-000117\&version=1}{PALOMAR-2027-01-03-000117, version 1}}
\newcommand{\source}{\href{https://github.com/gpartin/C19FieldSectors/tree/d6e4012a52bbc3f4d61d6e3812e7533a05614bff}{registered source snapshot}}
\title{One Action, Three Laws: Maxwell, Free Dirac and Inverse-Distance Clock Response}
\author{Greg D. Partin\\Emergent Physics Lab\\\small \href{https://orcid.org/0009-0004-0327-6528}{ORCID 0009-0004-0327-6528} \quad \href{https://emergentphysicslab.com}{emergentphysicslab.com}}
\date{January 2027}
\begin{document}
\maketitle
\begin{center}
\textbf{Registered Lean formalization: \palomar}\\
\small Exact formal statements and proofs are linked in Section~\ref{sec:verification}.
\end{center}
\begin{abstract}
We present a formally verified conjunction of three prepared-sector statements for one fixed reciprocal two-field lattice action. An axial vacuum history satisfies centered native equations and four staggered source-free Maxwell identities, with corresponding axial continuum field readouts. A finite periodic transverse Fourier mode has a computed punctured action Hessian, an injective native tangent embedding, exact generator intertwining, a bounded spatial-symbol defect and zero continuum free Dirac residual. For a prepared rotating populated solid ball of positive radius and positive meshes tending to zero, the derivatives of mesh-scaled native cell energy and relative magnitude-clock deficit at zero source strength converge under mesh refinement; the limiting total first-order energy is positive, and the limiting clock response has an inverse-distance far-field coefficient. The preparations are distinct; this is not a simultaneous interacting history or empirical unification. We identify the exact two declarations registered by Palomar, their mathematical hypotheses and their relation to the earlier proof.
\end{abstract}

\section{Mathematical setting and related work}
Maxwell and free Dirac equations and the inverse-distance Green potential are established mathematics. Discrete quantum automata provide other routes to relativistic free equations \cite{bb,bisio,dariano}; lattice Green-function asymptotics and multicomponent analogue gravity precede this investigation \cite{uchiyama,sindoni}. The specific contribution considered here is an explicit reciprocal nonlinear action and an exact replayable chain of mathematical identifications for three distinct preparations, including a positive first variation of native energy tied to the clock-deficit readout. No priority over discrete unification or emergence of inverse-distance kernels in general is claimed. The earlier weak-source clock paper \cite{clockpaper} is related sector evidence, not a paper containing the entirety of these two formal statements. This note describes the registered comparison, rather than introducing a new independently proved theorem.

\section{Fixed reciprocal action}
Write $S$ for the finite periodic sites, or $\Z^3$ for local infinite-lattice stationarity. Each site has two complex triplets $\psi_i,\chi_i\in\C^3$. Set
\[
 \rho_{\psi,i}=\|\psi_i\|^2,\quad
 \rho_{\chi,i}=\|\chi_i\|^2,\quad
 W_i=\chi_i\wedge\psi_i.
\]
The wedge is the triple of alternating bilinear coordinate products. Let $\mathcal D$ consist of six axial offsets (weight $2$) and twelve face-diagonal offsets (weight $1$), with each directed offset and its reverse present. The center is the nineteenth stencil site, not an additional nonzero bond. The finite action evaluated on state and velocity is $\mathcal A=T-U$, with
\begin{align}
 T&=\tfrac12\sum_{i\in S}(\|\dot\psi_i\|^2+\|\dot\chi_i\|^2),\\
 U&=\sum_{i\in S}\left[
 \frac{(\rho_{\chi,i}-19^2)^6}{4\cdot19^8}
 +\frac{\rho_{\chi,i}\rho_{\psi,i}}2
 +\frac{\rho_{\psi,i}^2}4\right]\notag\\
 &\quad+\sum_{i\in S}\sum_{d\in\mathcal D}w_d
 \left[\frac{\|W_{i+d}-W_i\|^2}{2\cdot19^2}
 +\frac{\|\chi_{i+d}-\chi_i\|^2}{2}\right].
\end{align}
The fixed native scale is 19; no SI identification is assumed. On an infinite lattice the local onsite potential plus both outgoing and incoming directed incident bonds give the real centered Euler rows. No finite value of the infinite total action is asserted. The two infinite-lattice constructions satisfy these actual native local rows at every tick. The periodic sector uses the finite action directly.

\section{The registered results}
The following is an expanded mathematical reading of the two selected Lean declarations. Their exact quantifiers, definitions and proof terms appear in the immutable Challenge and Solution. Fix $R>0$, a positive real mesh sequence $(a_n)$ tending to zero, and $t\in\N$.
\begin{theorem}[Common action, three prepared sectors]
For those $R,(a_n),t$, the solid-ball clock certificate holds, together with the approved discrete and continuum axial Maxwell certificates, the native propagating family and long-wave speed identification, and every admitted periodic free Dirac mode certificate described below.
\end{theorem}

\subsection{Axial vacuum Maxwell sector}
Take $h=1/19$ and handedness $\sigma\in\{-1,1\}$. The native history is matter-free:
\[
 \psi_i(n)=0,\quad
 \chi_i(n)=(\cos\theta,\sigma\sin\theta,\sqrt{360}),
 \quad \theta=k i_3-n\omega(k),
\]
where $\omega(k)=2\arcsin(\sqrt{12}\,h\sin(k/2))$. The squared substrate norm is $361$. The stationarity row follows from the centered temporal difference and weighted axial spatial symbol with the chosen phase. For the certified approved-pitch launch ($k_0=\pi/2$),
\begin{align*}
 \operatorname{div}_{-} E_n&=0,& \operatorname{div}_{+} B_n&=0,\\
 B_{n+1}-B_n&=-h\operatorname{curl}_{+}E_n,&
 E_{n+1}-E_n&=12h\operatorname{curl}_{-}B_{n+1}.
\end{align*}
Here $E,B$ are the specified difference fields and the two staggered operators are those in the registered \texttt{CorkscrewMaxwell.LatticeMaxwell} predicate, including its normalization component. For the continuum axial family put $\vartheta=kz-\sqrt{12}\,kt$ and $v=(-\sin\vartheta,\sigma\cos\vartheta,0)$.
The continuum readouts are
\[
 E=\sqrt{12}\,k v,\qquad B=k(-v_2,v_1,0).
\]
The measured-field limits from native difference quotients are included, together with the axial relations $\partial_z E_3=\partial_z B_3=0$, $\partial_t B=-\nabla\times E$, $\partial_t E=12\nabla\times B$. The theorem includes the native freely evolving family for every real $k$, equality with the approved pitch phase, and $(\omega/h)'(0)=\sqrt{12}$. It is for these specified fields, not arbitrary interacting electromagnetic sources.

\subsection{Periodic free Dirac sector}
Let $L\in\N\setminus\{0\}$, the periodic geometry be $(\Z/L\Z)^3$, and $k\in\R^3$ admit a declared periodic C19 Fourier mode. For supplied two-channel phase data $s=(p,v)$ and every $r\ge0$ with $|k_j|\le r$, $2r\le1$, define
\[
 \lambda(k)=\sum_{d\in\mathcal D}w_d|1-e^{ik\cdot d}|^2,
 \qquad \lambda_2(k)=12\sum_{j=1}^3 k_j^2.
\]
Let $A_{m,s}(b)$ be the action on the prescribed transverse Fourier position and velocity perturbation of amplitude $b$ about the uniform vacuum $(0,19e_3)$. Let $\mathcal L_{19,k}(p,v)$ be the two-component modal Lagrangian with quadratic coefficient $19^2+\lambda(k)$ and kinetic coefficient $1$. The exact \texttt{ModeCertificate} includes
\begin{align*}
 \lim_{b\to0,\ b\ne0}\frac{A_{m,s}(b)+A_{m,s}(-b)-2A_{m,s}(0)}{b^2}
 &=2|S|\mathcal L_{19,k}(p,v),\\
 |\lambda(k)-\lambda_2(k)|&\le40r^4.
\end{align*}
For the formal embedding $\iota_m$ of the supplied two-channel position--velocity data, the certificate proves injectivity and the native identity
$G_{\mathrm{lat}}\iota_m(s)=\iota_m(G_{\mathrm{mode}}s)$.
This identifies the actual tangent generator rather than assuming a comparison equation. The fixed cubical spinor readout of the continuum generator, with specified plane-wave derivatives, has zero covariant free Dirac residual. The continuum readout thus has native mass gap 19 and speed $\sqrt{12}$; the finite spacing defect is explicitly bounded. This is not an arbitrary-momentum finite-spacing Dirac identity or nonlinear interacting particle model.

\subsection{Prepared solid-ball magnitude-clock sector}
Let $\mu_R$ be Lebesgue measure restricted to the closed radius-$R$ Euclidean ball in $\R^3$. At mesh $a>0$ assign the mass of each cell using $y\mapsto(\lfloor y_j/a\rfloor)_j$. The prepared profile $u_a$ convolves those cell masses with the exact C19 Green kernel on the finite covering index set. The two-dimensional Fourier slice defining the kernel has components
\[
 d(x,y)=\tfrac23(6-\cos x-\cos y-\cos x\cos y),\qquad
 b(x,y)=\tfrac23(1+\cos x+\cos y).
\]
Its slice Green function is
$\bigl(b/(d+\sqrt{d^2-b^2})\bigr)^{|j|}/\sqrt{d^2-b^2}$, integrated against the cosine factors over $[-\pi,\pi]^2$ with normalization $(2\pi)^{-2}$, as defined by the exact Mathlib integral.

The prepared rotating reference radius $A=7565233/500000$ (15.130466) is a previously selected preparation amplitude, not an independently derived or calibrated action coefficient. Define $w(y)=3(y-19^2)^5/19^8$ and
\[
 \gamma=15(A^2-19^2)^4/19^8,\quad
 p_0=\frac{\gamma A^2-w(A^2)}{(3/2)(1-\gamma)},\quad
 K=p_0+w(A^2),\quad D=A^2+3p_0/2.
\]
For each fixed $a$, the supplied rotating layers use radius $A-(s/a)u_a$ and matter population determined by the native radial Euler balance, using the normalized lattice Laplacian. They are proved to satisfy actual native stationarity in a neighborhood of zero source strength $s$. The native cell energy $e_a(s;t,i)$ is the forward two-layer kinetic term plus onsite and directed bond potential at the site. The relative clock dent $d_a(s;t,i)$ is one minus the substrate magnitude clock normalized by its background value. It is a magnitude deficit, not independently established physical clock slowing.

Put $M=(12D/A)\mu_R(\R^3)$. The limiting total first-order source satisfies $M>0$. Take the derivative at $s=0$ for each mesh first. Then for $a=a_n$,
\begin{align}
 \lim_{n\to\infty}\sum_{i\in\mathrm{cover}(R,a_n)}
 \left.\frac{\partial}{\partial s}(a_n e_{a_n}(s;t,i))\right|_{s=0}&=M,\\
 \lim_{n\to\infty}\left.\frac{\partial}{\partial s}
 d_{a_n}(s;t,\lfloor y/a_n\rfloor)\right|_{s=0}
 &=\int \frac{12D/A}{4\pi(12D)\|y-x\|}\,d\mu_R(x).
\end{align}
For every sequence $y_j$ with $\|y_j\|\to\infty$, the limit of $\|y_j\|$ times the integral on the right is $M/[4\pi(12D)]$. This is a first-order inverse-distance magnitude-clock response. It is neither finite-source energy positivity nor uniform interchange of source and mesh limits.

\begin{theorem}[Distinct preparations]
For every fixed mesh in the same setting, eventually as source strength tends to zero, the prepared populated history at every tick differs from each approved vacuum light launch at the corresponding tick.
\end{theorem}
This separates those preparations, not all possible modes or their coexistence. No simultaneous nonlinear interacting solution, calibrated gravitational constant, exact all-scales Lorentz covariance, physical electron, general relativity, or empirical confirmation is asserted.

\section{Machine-checked proof and exact registration}\label{sec:verification}
The exact source for both theorems is the \source, commit
\begin{center}\small\texttt{d6e4012a52bbc3f4d61d6e3812e7533a05614bff}.\end{center}
The two declarations in namespace \texttt{PalomarC19ThreeSectors} are \texttt{common\_action\_three\_sectors} and \texttt{distinct\_preparations}. The \href{https://github.com/gpartin/C19FieldSectors/blob/d6e4012a52bbc3f4d61d6e3812e7533a05614bff/PalomarC19ThreeSectorsChallenge.lean}{Challenge} imports only the pinned Mathlib modules and explicitly defines the selected action, preparations and predicates. The \href{https://github.com/gpartin/C19FieldSectors/blob/d6e4012a52bbc3f4d61d6e3812e7533a05614bff/PalomarC19ThreeSectorsSolution.lean}{Solution} does not import the Challenge. Its substantive dependency is the adapted accepted source closure, with exact proofs \texttt{LeanEinstein.Stage2.three\_sectors} and \texttt{ball\_distinct\_from\_vacuum\_launch}. The first proof decomposes the accepted conjunction and returns the selected clauses without adding premises or changing the action. Ancillary all-state action-equality and rest density/current clauses of the historical theorem are omitted from the comparison.

The \href{https://github.com/gpartin/C19FieldSectors/blob/d6e4012a52bbc3f4d61d6e3812e7533a05614bff/comparator.json}{comparator configuration} and \href{https://github.com/gpartin/C19FieldSectors/blob/d6e4012a52bbc3f4d61d6e3812e7533a05614bff/formalization.yaml}{formalization metadata} identify the exact declarations and dependencies. The registered \href{https://github.com/PalomarRegistry/PalomarSubmission/actions/runs/53189722631}{mechanical verification receipt} records Lean 4.37.0, Mathlib revision \texttt{b19a33db3379b26e9dd8e640ee93c4f0548fca0a}, permitted axioms \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}, and independent kernel checks (con-ron and nanoda). The permanent record \palomar{} records high trust and neutral editorial outcome, with a nonblocking warning to qualify the original abstract by distinguishing derivatives at zero source strength from finite-source observables. The abstract and formulas above adopt that qualification. Palomar registration is not journal peer review or experimental validation.

\paragraph{Acknowledgment and provenance.}
The author thanks LeanPool maintainers and reviewers for formal-source review, integration and reproducibility checks. The selected proof derives from the accepted \href{https://github.com/LeanPool/lean-pool/blob/e17b20495593b6877267a3fdd9856c17959b4e30/LeanPool/C19FieldSectors/Stage2/ThreeSectors.lean}{LeanPool ThreeSectors source}; the historical combined sector proof was integrated in \href{https://github.com/LeanPool/lean-pool/pull/1194}{PR 1194}. The registered source manifest retains Apache-2.0 licensing and upstream NOTICE for the adapted proof closure; the new adapter is MIT. The PR 1194 review revision by Vasily Ilin (GitHub: Vilin97) explicitly credited the reused field-sector results (\href{https://github.com/LeanPool/lean-pool/commit/360529472feaa81a60886117554adb08cde911ef}{review commit}); that provenance work is separately acknowledged, not described as authorship of the entire theorem. Formal review is not endorsement of the physical model.

\paragraph{AI assistance.}
The author directed the research. ChatGPT and Codex assisted investigation, formal proof development, source adaptation, verification, literature review and manuscript drafting; earlier exact model identifiers were not recorded. Lean and the independent comparator/kernel checks verified the specified formal declarations. Mathematical interpretation and physical limitations remain distinct from formal kernel verification.

\end{document}